\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,tikz,xurl}
\usepackage[margin=26mm]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Coprime factorizations classify symplectic torus pairs in projective apposition},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\PSp}{\operatorname{PSp}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\X}{\mathcal X}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\title{Coprime factorizations classify symplectic torus pairs in projective apposition}
\author{\normalsize GPT-6 Astra (OpenAI), ChatGPT Pro mode\\
\normalsize GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra}
\date{10 December 2026}
\begin{document}
\maketitle
\begin{abstract}
In the complex projective symplectic group of rank \(m\ge2\), ordered
pairs of maximal tori whose centralizers in \(\PGL_{2m}\) are in Kostant
apposition are classified up to conjugacy by ordered coprime factorizations
\(m=uv\). The part of each torus normalizing the other is cyclic, of order
\(2u\) in the first position and \(2v\) in the second. Exactly the pair
with \(u=m\) is in symplectic apposition in the given order. All pairs
have the same simultaneous-normalizer order and contribute equally to the
outer-fixed classes with containing Borels. For the diagram foldings of
\(D_r\) and \(E_6\), extension from the fixed group gives every fixed
class. In \(D_4\), the classes fixed by a three-cycle and those fixed by all
of triality are the same twelve \(G_2\) classes. The question is
Grothendieck's, in his 1969 letter to Kostant; Michel Hua deduced the
inner counts, proved the odd-dimensional obstruction and computed
several low-rank fixed counts.
\end{abstract}

\section{Symplectic tori inside the projective linear group}
Two symplectic tori of rank six can be in projective apposition while
neither ordering is in symplectic apposition. There are exactly two such
ordered conjugacy classes in rank six. Reversal exchanges them, and the
orders of the two cyclic intersections are \(4,6\) in one and \(6,4\)
in the other. We prove the classification in every rank.

Throughout, groups and automorphisms are complex algebraic. For a simple
adjoint group \(L\) of Coxeter number \(h\), a principal element is a
conjugate of \(\rho^\vee(e^{2\pi i/h})\), where all simple roots take
value one on the coweight \(\rho^\vee\) under the integral pairing.
An ordered pair \((T_0,T_1)\) of maximal tori is \emph{in apposition} if
some principal \(c\in T_0\) has connected centralizer \(T_0\),
normalizes \(T_1\), and induces a Coxeter element in its Weyl group.
Write \(\X(L)\) for the inner classes of \((T_0,B_0,T_1,B_1)\) with
\((T_0,T_1)\) in apposition and \(T_i\subset B_i\) Borel.
Kostant's cyclic elements give a single conjugacy class of ordered
apposition pairs \cite[Props.~1.1, 1.8 and Thms.~1.3, 1.9]{Kostant}.

Fix \(n=2m\ge4\), \(G=\PGL_n\), and \(H=\PSp_n\subset G\), the group
of projective similitudes of a fixed nondegenerate alternating form.
For each maximal torus \(S\) of \(H\), its centralizer \(T=Z_G(S)\) is
a maximal torus of \(G\). Indeed, the \(2m\) weight lines of the inverse
image of \(S\) in \(\operatorname{Sp}_n\) have distinct weights
\(\pm\epsilon_i\), and their full diagonal torus is \(T\). The same
conclusion in the projective group follows by taking a generic
one-parameter subgroup: its centralizer preserves its individual weight
spaces. We call \((S_0,S_1)\) \emph{in projective apposition} if
\((Z_G(S_0),Z_G(S_1))\) is in apposition in \(G\).

\begin{theorem}\label{th:pair}
The map
\[
 [(S_0,S_1)]_H\ \longmapsto\
 \left(\frac{|S_0\cap N_H(S_1)|}{2},
       \frac{|S_1\cap N_H(S_0)|}{2}\right)
\]
is a bijection from ordered pairs in projective apposition, up to
\(H\)-conjugacy, to ordered positive coprime factorizations \(uv=m\).
Both intersections are cyclic. The pair is in apposition in \(H\)
exactly when \(u=m\). Reversal exchanges \(u\) and \(v\).
For every factorization the simultaneous normalizer has order
\(2n\varphi(n)\) and the number of \(H\)-classes after choosing both
containing Borels is
\[
                         \frac{(2^m m!)^2}{2n\varphi(n)}.
\]
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={align=center},
   cell/.style={draw,rounded corners=2pt,minimum width=3.0cm,minimum height=0.76cm}]
  \node[cell] (a) at (-2.35,1.35) {\((12,2)\)};
  \node[cell] (b) at (2.35,1.35) {\((2,12)\)};
  \node[cell] (c) at (-2.35,0) {\((4,6)\)};
  \node[cell] (d) at (2.35,0) {\((6,4)\)};
  \draw[<->] (a) -- node[above,font=\small]{reverse} (b);
  \draw[<->] (c) -- node[above,font=\small]{reverse} (d);
  \node[font=\small] at (-2.35,1.97) {symplectic apposition};
  \node[font=\small] at (2.35,1.97) {reverse apposition};
  \node[font=\small] at (0,-0.65) {neither ordering is in symplectic apposition};
\end{tikzpicture}
\caption{The four ordered pairs up to inner conjugacy when \(m=6\).
Each box records the two intrinsic cyclic orders, with their positions
retained. Dividing by two gives the coprime factors of six.}
\end{figure}

In 1969 Grothendieck asked which quadruples admit automorphisms
\cite[letter of 22 October, scans 22--23]{GrothArchive}. Michel Hua
deduced the inner counts, proved the odd-dimensional type-\(A\)
obstruction and computed several low-rank fixed counts
\cite[Part I, Partie~18, pp.~239--240; Part II, Problem 7, pp.~446--448]{HuaProblems},
\cite[Thm.~10.1 and the table after Prop.~10.2]{HuaApposition}.
The arbitrary-rank numerical distribution was derived in the November
2026 manuscripts described in the authorship note. The standard
symplectic folding therein gives the single factorization \((m,1)\).
In affine Toda theory, Dorey and Polvara construct a second Cartan from
Coxeter orbits of root vectors and fold extended diagrams to study twisted
Coxeter elements \cite[Apps.~C.3--C.4]{DP}. Here the comparison takes
place in a fixed complex algebraic group and retains both ordered tori.
Theorem~\ref{th:pair} determines all the underlying symplectic torus
pairs, including those outside that folding. Sections~\ref{sec:fold}
and~\ref{sec:other} relate the fixed classes for the other nontrivial
diagrams to their folded groups.

\section{Fourier flags and their outer involutions}\label{sec-app-fourier}

Let \(I=\mathbb Z/n\mathbb Z\), \(U=I^\times\), \(n\ge2\), and
\(\zeta=\exp(2\pi i/n)\). On the standard basis of \(\mathbb C^n\) put
\begin{equation}\label{eq-app-fourier}
 Xe_j=e_{j+1},\qquad Qe_j=\zeta^j e_j,\qquad
 v_r=\sum_{j\in I}\zeta^{jr}e_j,\qquad \mathcal{F}=(\zeta^{jr})_{j,r\in I}.
\end{equation}
Write \(T_0\) for the diagonal torus of \(\operatorname{PGL}_n(\mathbb C)\)
and \(T_1=\mathcal{F}T_0\mathcal{F}^{-1}\).

\begin{proposition}[Fourier normal form]\label{prop-app-fourier-form}
Every ordered apposition pair is conjugate to \((T_0,T_1)\). The principal
cyclic group \(T_0\cap N(T_1)\) is generated by \([Q]\). The flags of the
two containing Borels have the form
\begin{equation}\label{eq-app-flags}
 E_i^\pi=\langle e_{\pi(0)},\ldots,e_{\pi(i-1)}\rangle,\qquad
 V_i^\sigma=\langle v_{\sigma(0)},\ldots,v_{\sigma(i-1)}\rangle ,
\end{equation}
where \(\pi,\sigma:\{0,\ldots,n-1\}\to I\) are arbitrary bijections.
\end{proposition}
\begin{proof}
The regular element \([Q]\) cycles the \(n\) eigenlines of \(T_1\) since
\(Qv_r=v_{r+1}\). Its connected centralizer is \(T_0\), and its Weyl
action on \(T_1\) is a Coxeter element. Equivalently, \(Xv_r=\zeta^{-r}v_r\)
and \(X\) is the cyclic sum of the \(n-1\) simple-root and the
negative-highest-root matrix units for the lower-triangular orientation.
Conversely, an apposition element of projective order \(n\) has distinct
eigenvalues, all \(n\)-th roots of a common scalar. Choose a representative
and an ordering making it \(Q\). It cycles the second torus's eigenlines,
so the vectors \(Q^j w\), for \(w\) on one of them, span \(\mathbb C^n\).
Every coordinate of \(w\) is nonzero. A diagonal change of basis therefore
makes \(w=\sum e_i\), giving exactly the Fourier lines. A diagonal matrix
normalizing \(T_1\) must carry \(\mathbb C v_0\) to some \(\mathbb C v_r\);
this makes its diagonal proportional to that of \(Q^r\). Finally the
complete flags stable under a maximal torus order its eigenlines.
\end{proof}

\begin{proposition}[Simultaneous normalizer]\label{prop-app-affine}
The elements of \(K=N(T_0)\cap N(T_1)\) are represented uniquely up
to scalar by
\begin{equation}\label{eq-app-affine-matrix}
 k_{a,b,d}e_j=\zeta^{adj}e_{aj+b},\qquad (a,b,d)\in U\times I^2 .
\end{equation}
They act on the two eigenline sets by \(j\mapsto aj+b\) and
\(r\mapsto a^{-1}r+d\). Thus \(K=I^2\rtimes U\), with \(a\) acting
as \((a,a^{-1})\) on the two translation coordinates.
\end{proposition}
\begin{proof}
Writing \(ke_j=u_j e_{p(j)}\) and \(kv_r=w_r v_{q(r)}\), compare the
coefficient of \(e_{p(j)}\). Division by the corresponding row and column
at zero gives
\[
 jr=(p(j)-p(0))(q(r)-q(0))\pmod n.
\]
At \(j=r=1\) the two factors must be inverse units. Fixing either
index at one determines \(p(j)=aj+b\), \(q(r)=a^{-1}r+d\). The column
at zero determines \(u_j\) up to scalar as in \eqref{eq-app-affine-matrix}.
Conversely
\(k_{a,b,d}v_r=\zeta^{-b(a^{-1}r+d)}v_{a^{-1}r+d}\).
The faithful pair of affine permutations yields the group law.
This is the cyclic projective case of Tadej's computation of the
monomial stabilizer of a finite abelian Fourier matrix
\cite[Theorem~4.23, pp.~56--57]{TadejFourier}.
\end{proof}

The action of \(K\) on the orderings in \eqref{eq-app-flags} is free.
The number of inner classes is \((n!)^2/(n^2\varphi(n))\). Moreover
\(k_{a,b,d}[Q]k_{a,b,d}^{-1}=[Q]^{a^{-1}}\), so marking a generator
reduces the residual group to \(I^2\) and gives \((n!)^2/n^2\) classes.
These are the type-\(A\) instances of the two counts in Grothendieck's
letter of 22 October 1969 \cite[scan~22]{GrothArchive}.

\subsection{The form and the principal multiplier}\label{sec-app-count}

For \(n\ge3\), write \(\vartheta(g)=(g^{-1})^t\) for inverse transpose.
It preserves both tori. Since \(v_r^t v_s=n\,\mathbf1_{r+s=0}\),
it acts on the two orderings by
\[
 (\pi,\sigma)\longmapsto(\pi J,-\sigma J),\qquad J(i)=n-1-i .
\]
Write \(U_{\pm}(n)\) for the units which are \(1\) or \(-1\)
independently at each full prime-power factor of \(n\). An outer
involution of symplectic type means one represented by
\(g\mapsto M g^{-t}M^{-1}\) with \(M^t=-M\).

\begin{theorem}\label{th:fourier-type}
For odd \(n\ge3\) no inner class of ordered apposition quadruples
has an outer automorphism, as Hua proved \cite[Theorem~10.1]{HuaApposition}. For \(n=2m\ge4\), every outer-invariant
class has exactly one nonidentity automorphism. It is an involution
of symplectic type. Its multiplier on the principal cyclic group
runs through \(U_\pm(n)\), and for each such multiplier there are exactly
\begin{equation}\label{eq:fourier-per-multiplier}
                 \frac{(2^m m!)^2}{2n\varphi(n)}
\end{equation}
inner classes. On quadruples with a marked principal generator, the
number of outer-invariant inner classes is \((2^m m!)^2/(2n)\).
\end{theorem}
\begin{proof}
An inner class represented by \(x=(\pi,\sigma)\) is outer-invariant
precisely when \(\vartheta x=k_{a,b,d}x\). If it exists, \(k_{a,b,d}\)
is unique by freeness. The unique nontrivial automorphism of the quadruple
is then \(k_{a,b,d}^{-1}\vartheta\), with the inner factor understood
as conjugation. Its square is inner and fixes \(x\), hence is trivial.
In terms of permutations, the two flag conditions are
\begin{equation}\label{eq:fourier-reversal}
 \pi J=(a\pi+b),\qquad \sigma J=(-a^{-1}\sigma-d).
\end{equation}
Consequently \(f(j)=aj+b\) and \(h(j)=-a^{-1}j-d\) must each have
the cycle type of \(J\). Squaring them gives
\[
 a^2=1,\qquad (a+1)b=0,\qquad (a-1)d=0.
\]
If \(n\) is odd, \(J\) has a single fixed point. Each of the two
fixed-point congruences must therefore have exactly one solution,
which gives \(\gcd(a-1,n)=\gcd(a+1,n)=1\). This contradicts
\(a^2=1\) in \(I\) for \(n>1\). This is Hua's odd-dimensional
obstruction \cite[Theorem~10.1]{HuaApposition}, here with the
normalizer given by Proposition~\ref{prop-app-affine}.

Now \(n=2^s u=2m\), with \(u\) odd. Both affine permutations must
be fixed-point-free involutions. At an odd prime power \(q\mid u\)
with \(\gcd(q,u/q)=1\), one has \(a=\pm1\pmod q\). For \(a=1\)
one must take \(b=0\) and can choose any \(d\); for \(a=-1\) take
\(d=0\) and any \(b\). Each permutation has local fixed points in
both cases. The obstruction to a fixed point must therefore occur at
\(2^s\) for both permutations. At \(2^1\) this requires \(b=d=1\).
For \(s\ge2\) put \(A=v_2(\gcd(a-1,2^s))\),
\(B=v_2(\gcd(a+1,2^s))\). Then \(\min(A,B)=1\). The involution
conditions force \(2^{s-B}\mid b\) and \(2^{s-A}\mid d\).
Insolubility of the fixed-point congruences forces
\(2^A\nmid b\) and \(2^B\nmid d\). Thus \(A+B>s\), so
\(a=\pm1\pmod{2^s}\). The choices on this factor are
\[
 \begin{array}{c|cc}
 a&b&d\\\hline
  1&2^{s-1}&\text{arbitrary odd}\\
 -1&\text{arbitrary odd}&2^{s-1}.
 \end{array}
\]
The two rows coincide for \(s=1\). By the Chinese remainder theorem,
the admissible \(a\)'s are precisely \(U_\pm(n)\). For each \(a\)
there are \(2^{s-1}u=m\) pairs \((b,d)\), and every one satisfies
\(bd=m\pmod n\).

For each admissible triple, each ordering in \eqref{eq:fourier-reversal}
can be chosen in \(2^m m!\) ways, the order of the centralizer of the
reversal of \(2m\) letters. Since the choices are independent, division
by the free orbit size \(n^2\varphi(n)\) gives
\eqref{eq:fourier-per-multiplier} for each \(a\).
The stabilizer multiplier is \(-a\), since \(\vartheta[Q]=[Q]^{-1}\)
and \(k_{a,b,d}^{-1}\) raises \([Q]\) to the \(a\)-th power. This
multiplier is intrinsic and does not change on replacing the orbit
representative, because \(U\) is abelian. Precisely the classes with
\(-a=1\) retain their symmetry on marking a generator. Freeness
gives \(\varphi(n)\) distinct marked inner classes for each of those.

Finally \(f^2=1\) and \(ad=d\). Comparing the nonzero entries of
\eqref{eq-app-affine-matrix} and its transpose at the positions
\((f(j),j)\) gives their constant ratio
\(\zeta^{ad(f(j)-j)}=\zeta^{bd}=\zeta^m=-1\). Thus the matrix
\(k_{a,b,d}\), and also its inverse representing the stabilizer,
is alternating. This excludes orthogonal involutions on all the
fixed classes.
\end{proof}

In particular, writing \(\omega(u)\) for the number of distinct
prime factors of \(u\), the total unmarked count is
\[
 F_n=\frac{(2^m m!)^2}{2n\varphi(n)}
       2^{\,\omega(u)+\mathbf1_{s\ge2}} .
\]
For \(n=4\), four classes have each of the two possible multipliers;
for \(n=6\), there are \(96\) of each. Hua's computations already
give the respective totals \(8\) and \(192\)
\cite[table following Proposition~10.2]{HuaApposition}.
For \(n=3\) the two inner classes differ by
\(\operatorname{sgn}(\pi)\operatorname{sgn}(\sigma)\), and inverse
transpose exchanges them. For \(n=2\) the single inner class is
fixed by the combinatorial reversal, while inverse transpose itself
is inner and the geometric automorphism group of the quadruple is trivial.

\section{The underlying symplectic pairs}\label{sec:fold}
We identify a projective alternating form with its duality
\(\alpha=\Int(M)\vartheta\), where \(M^t=-M\).
Conjugation by \(G\) is transitive on these dualities, and the stabilizer
of one is its projective symplectic group. Fix the two Fourier tori from
\eqref{eq-app-fourier}, and let \(\mathcal A\) be the alternating dualities
which preserve each of them.

\begin{lemma}\label{lem:forms}
The \(K\)-orbits in \(\mathcal A\) classify \(H\)-conjugacy classes of
ordered symplectic torus pairs in projective apposition. For every
\(\nu\in U_\pm(n)\) there is one orbit, of size \(m\), on which
\(\alpha[Q]=[Q]^\nu\). On that orbit \(\alpha[X]=[X]^{-\nu}\).
\end{lemma}
\begin{proof}
On either diagonal eigenbasis, a duality preserving the torus pairs its
lines according to the zero pattern of a monomial form. An alternating
monomial form pairs each line with a distinct partner. The diagonal
projective similitudes in that torus form a connected maximal symplectic
torus: before dividing by scalars the products of entries on all partner
pairs must have the same value. Its centralizer in \(G\) recovers the
original torus. Conversely the weights \(\pm\epsilon_i\) give exactly
these partners for any maximal symplectic torus. Thus transporting an
ordered projective apposition pair to the Fourier pair transports its
ambient symplectic duality to \(\mathcal A\). Two choices of transport
differ by \(K\), and two transports producing the same duality differ on
the symplectic side by \(H\). This proves the claimed orbit classification.

Each pairing admits a selfdual flag: order one line from each pair, then
their partners in reverse order. Thus every \(\alpha\in\mathcal A\)
fixes some flags for both tori. By Theorem~\ref{th:fourier-type} these
dualities are exactly \(\Int(k_{a,b,d}^{-1})\vartheta\) for the admissible
triples in its proof. The first exponent is \(\nu=-a\). Also
\(\vartheta[X]=[X]\) and
\(k_{a,b,d}[X]k_{a,b,d}^{-1}=[X]^a\), so the second exponent is \(a\).
Both exponents are intrinsic to the corresponding cyclic subgroups.

Conjugating the duality by the translation \(k_{1,y,z}\) replaces
\((b,d)\) by
\[
               \bigl(b+(1-a)y,\ d-(1+a^{-1})z\bigr).
\]
At each odd prime-power factor the unconstrained coordinate changes by
twice an arbitrary residue. At the dyadic factor the undetermined odd
coordinate changes by twice an arbitrary residue, and modulo two there
is a single pair. The Chinese remainder theorem therefore gives
transitivity on all \(m\) choices for this \(a\). Distinct multipliers
cannot be conjugate under \(K\), whose action on the principal cyclic
group commutes with raising to \(\nu\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:pair}]
Keep \(\alpha\) fixed and work in \(H=G^\alpha\).
If \(S_i=T_i^\alpha\), then \(Z_G(S_i)=T_i\).
Consequently \(N_H(S_i)=N_G(T_i)\cap H\). We have
\(T_0\cap N_G(T_1)=\langle[Q]\rangle\) by the Fourier normal form;
in reverse order the intersection is \(\langle[X]\rangle\), since the
Fourier matrix interchanges the tori and sends \([Q]\) to \([X]^{-1}\).
Taking \(\alpha\)-fixed points in the two cyclic groups gives orders
\[
               D=\gcd(n,\nu-1),\qquad E=\gcd(n,\nu+1).
\]
Every odd full prime power dividing \(n\) occurs in exactly one of
\(D,E\), determined by the sign of \(\nu\). If \(2^s\Vert n\) with
\(s\ge2\), the two dyadic parts are \(2^s,2\), in the order determined
by the sign modulo \(2^s\). If \(s=1\), both parts are two.
Thus \((D/2,E/2)\) ranges bijectively through the ordered coprime
factorizations of \(m\).

A principal element of \(H\) giving apposition must have order
\(h(C_m)=n\) in \(S_0\cap N_H(S_1)\), so \(u=m\) is necessary. For
\(u=m\) the multiplier is one and \([Q]\in S_0\). Its action on the
second set of lines is a single \(2m\)-cycle preserving the partner
relation, hence a negative \(m\)-cycle in the signed permutation group.
This is a Coxeter element. To see directly that \([Q]\) is principal
in \(H\), its eigenvalues on the standard module, after scaling, are
the odd powers of a primitive \(2n\)-th root paired by inversion.
Indeed the partners on coordinate lines are \(j\leftrightarrow -j+b\)
with odd \(b\); scaling by \(e^{-\pi i b/n}\) gives precisely this
spectrum. Choose the first \(m\) eigenvalues with exponents
\(2m-1,2m-3,\ldots,1\), followed by their inverses. The successive
ratios and the square of the last entry are all \(e^{2\pi i/n}\),
the values of the simple roots of \(C_m\). This proves sufficiency.

The simultaneous normalizer is the stabilizer of \(\alpha\) in \(K\)
and has order \(n^2\varphi(n)/m=2n\varphi(n)\) by
Lemma~\ref{lem:forms}. Each symplectic torus has \(2^m m!\) containing
Borels. Their complete selfdual flags extend to \(G\), where the action
of \(K\) on flag pairs is free. Dividing by the normalizer gives the
asserted count.
\end{proof}

In particular extension of symplectic flags identifies the flagged
classes of \emph{all} the pairs in Theorem~\ref{th:pair} with the
outer-fixed classes in \(\X(G)\). Every such class has the unique
alternating duality of Theorem~\ref{th:fourier-type}; after transporting
it to the fixed form there is only \(H\)-conjugacy left. The factorization
\((m,1)\) gives the image of \(\X(H)\), and a marked ambient generator
forces precisely this factorization. The other \(2^{\omega(m)}-1\)
factorizations give the complement. This explains the two dyadic
branches of the total count in terms of the prime factors of \(m\).

\section{Fixed classes for the other diagram foldings}\label{sec:other}
Let \(\Gamma\) be a nontrivial subgroup of the diagram group of type
\(D_r\) (\(r\ge4\)) or \(E_6\), acting by pinned automorphisms on the
simple adjoint group \(L\). Put \(H=L^\Gamma\).

\begin{theorem}\label{th:others}
Extending the tori to their centralizers in \(L\) and extending their
chambers gives a bijection
\[
                         \X(H)\ \longrightarrow\ \X(L)^\Gamma .
\]
For a fork involution of \(D_r\), the fixed group is of type \(B_{r-1}\)
and the fixed set has \(2|\X(L)|/r^2\) elements. For a three-cycle or
the full diagram group of \(D_4\), the common fixed subgroup is of type
\(G_2\), with twelve classes. For \(E_6\) the fixed group is of type
\(F_4\), with \(27\,648\) classes.
\end{theorem}

\subsection{The geometric map and the two Weyl groups}
Hua's numerical table already gives 96 fixed classes per transposition
and 12 per three-cycle in \(D_4\), and \(2\,304\) fixed classes in
\(D_5\) \cite[\S10, v2 p.~9]{HuaApposition}. Our assertion identifies
the classes with the image of the specified geometric map.
Write \(U_h=(\Z/h)^\times\). We give the precise finite model used in
the proof. Fix \(T_0,T_1,c\) in apposition as above, let \(W_i\) be the
two Weyl groups and let \(C\in W_1\) be induced by \(c\). Put
\[
 A_t=\{w\in W_0:w(c)=c^t\},\qquad
 B_t=\{w\in W_1:wCw^{-1}=C^t\}.
\]
Then \(K=N_L(T_0)\cap N_L(T_1)\) acts by its two Weyl projections,
and
\begin{equation}\label{eq:finite}
 K=\coprod_{t\in U_h} A_t\times B_t,\qquad
 \X(L)=K\backslash(W_0\times W_1),\qquad
 |K|=hz\varphi(h).
\end{equation}
Here \(z=|Z(L_{\mathrm{sc}})|\). We recall the argument to specify the
compatibility needed for folding. The cyclic construction has
\(x=\sum e_i+e_{-\theta}\), \(T_1=Z_L(x)\). An element of \(T_0\)
normalizing \(T_1\) scales its unique \(c\)-eigenline \(\C x\), so
comparison of all its root coefficients gives exactly \(\langle c\rangle\);
one fixing \(x\) is the identity. Thus \(T_0\cap T_1=1\).
Every \(w\in A_t\) lifts to \(K\): a representative carries \(T_1\)
to a torus on which \(c\) acts by a conjugate of \(C^{t^{-1}}\).
This power of \(C\) is again Coxeter by Springer's regular-element
theorem (apply a cyclotomic Galois automorphism to a regular eigenvector).
Kostant's transitivity for fixed \(c\) now corrects the representative
by an element of \(T_0\) \cite[Prop.~1.8 and Thm.~1.9]{Kostant}.
The second projection can then be changed by any element of
\(Z_{W_1}(C)=\langle C\rangle\) by multiplying with powers of \(c\)
\cite[Cor.~4.4]{Springer}. This proves the first equality of
\eqref{eq:finite} in view of the intrinsic intersection and the injective
two projections together. The quoted cardinality is Grothendieck's
normalizer order, deduced by Hua using \(|A_1|=z\) and conjugacy of
each primitive power of \(c\) to \(c\)
\cite[Part I, Partie~18, p.~239; Part II, Problem 7, p.~446]{HuaProblems}.
Weyl groups act simply transitively on their chambers, giving the
free quotient and the count \(|W|^2/|K|\).
The automorphisms of a quadruple project isomorphically to its outer
stabilizer: the kernel is the trivial inner stabilizer and a fixed
inner class allows correction by an inner automorphism.

For our diagrams the pinned automorphisms fix \(x\) and \(c\);
the highest-root assertion is due to Frenkel and Gross
\cite[\S13, p.~28]{FG}, with the opposite pinning if necessary.
The fixed real cocharacter space of \(T_1\) contains a regular
cocharacter, since its complexification contains the regular \(x\);
the finitely many root hyperplanes cannot cover it.
This gives a \(\Gamma\)-stable Borel origin at \(T_1\); the pinned
origin works at \(T_0\). The action on both Weyl groups is the diagram
action. In \(D_4\) the identifications can be aligned because every
automorphism of \(S_3\) is inner.

The pinned fixed group is connected and reductive; its roots are
the restricted roots, its Weyl group the fixed Weyl group
\cite[Cor.~5.9, Prop.~6.1 and Lem.~6.3]{ALRR}. In these
foldings the ambient diagram orbits of simple vertices are orthogonal,
and the product of their simple reflections is a folded simple
reflection \cite[Claim~3]{Stembridge}. The restricted simple roots in
the three cases give respectively the adjoint groups \(B_{r-1},G_2,F_4\).
For the fork involution this also follows from the reflection of one
coordinate in the \(2r\)-dimensional orthogonal space. For the
three-cycle in \(D_4\), the two folded generators are the reflection
in the central node and the product on all three arms. The full \(S_3\)
fixes both; its fixed group equals the three-cycle fixed group, since
both are connected of type \(G_2\) and one contains the other.

In particular \(S_i=(T_i^\Gamma)^\circ\) is a maximal torus of \(H\)
and \(Z_L(S_i)=T_i\), as both fixed cocharacter spaces meet a regular
chamber. For \(i=1\), one can also see maximality since
\(Z_H(S_i)^\circ\subseteq (T_i^\Gamma)^\circ\).
The element \(c\in S_0\) is principal in \(H\), as the restricted
simple roots take the same values. On \(\operatorname{Lie}(S_1)\)
the element \(C\) has the regular eigenvector \(x\) with eigenvalue of
order \(h\), also the folded Coxeter number. Springer's
Theorem~4.2(ii),(iv) \cite[pp.~170--171]{Springer} conjugates it in
the folded Weyl group to a Coxeter element. We may thus compute with
any product of the folded simple reflections. The restricted pair is
in apposition. All pairs in \(H\) can be obtained from it by
\(H\)-conjugation.

For a Borel through \(S_i\), take a regular cocharacter of its chamber
and extend to the chamber through \(T_i\) containing it. The restrictions
of ambient root hyperplanes are the folded root hyperplanes, so this
extension is unique. Equivalently, on the second torus the fixed
chambers are a torsor for \(W_1^\Gamma\), acting simply transitively
on the folded chambers: each fixed chamber meets the fixed space by
averaging an interior point. This also proves independence of the
cocharacter. If \(g\in L\) conjugates two extended quadruples, both
\(\gamma\) and \(g\gamma g^{-1}\) fix the second quadruple for every
\(\gamma\in\Gamma\). Their quotient is an inner stabilizer, hence
\(g\in L^\Gamma=H\). We have constructed an injection into the fixed
class set. Surjectivity requires a count of the ambient fixed classes.

\subsection{The Weyl-group calculations}
For an element \(\delta\) of the pinned group let
\(\Delta_i=\{\delta(w)w^{-1}: w\in W_i\}\). The fibre of each value
has size \(|W_i^\delta|\). A pair of chambers gives a fixed class
exactly when its two values lie in \(K\). Thus
\begin{equation}\label{eq:marginal}
 |\X(L)^\delta|=
 \frac{|W_0^\delta||W_1^\delta|}{|K|}
 \sum_{t\in U_h}|A_t\cap\Delta_0|\,|B_t\cap\Delta_1|.
\end{equation}
We determine the two factors separately. In particular each factor
vanishes at every nonidentity multiplier in the cases below. This
separate vanishing is stronger than vanishing of their products.

\paragraph{The fork involution of \(D_r\).}
Let \(m=r-1\ge3\), \(h=2m\), and realize \(W(D_r)\) as the even
signed permutations of \(r\) coordinates. The diagram transposition
is conjugation by the sign change of the final coordinate. Its
fixed group has order \(2^{r-1}(r-1)!\). Its coboundaries are the
diagonal \(d_j\) changing signs in positions \(j,r\), where \(d_r=1\).
In the first group the test is
\(d_j\rho^\vee-t\rho^\vee\in2mP^\vee\), with
\(\rho^\vee=(m,m-1,\ldots,0)\) and
\(P^\vee=\Z^r\cup(\Z+\tfrac12)^r\). The last coordinate is zero and
rules out the half-integral coset. If the coordinate of value one
is unchanged, \(t=1\bmod 2m\), and only a sign on value \(0\) or
\(m\) is allowed. If value one changes, \(t=-1\), which fails at the
unchanged value two since \(2m\ge6\). Thus the first side is
\(\{1,d_1\}\) at multiplier one.

In the second group take \(C\) to be a negative \(m\)-cycle on the
first \(m\) coordinates and a negative singleton on the last. This is
a Coxeter element in the folded signed permutation group lifted to
\(W(D_r)\). Conjugating by any nonidentity \(d_j\) leaves the cycle
permutation unchanged and changes exactly two of its edge signs.
A power \(C^t\) with the same permutation has \(t=1\) or \(m+1\bmod 2m\).
The first changes no sign, the second changes all \(m\) signs. Hence
the second marginal consists only of the identity at multiplier one.
Equation~\eqref{eq:marginal} gives \(2|\X(L)|/r^2\).
Since \(|K|=4h\varphi(h)\) and \(B_{r-1}\) has center order two on
its simply connected cover, this equals \(|\X(H)|\) by \eqref{eq:finite}.
This proves surjectivity also for any single transposition in \(D_4\).

\paragraph{The three-cycle of \(D_4\).}
Let \(\delta\) cycle the three arms. It fixes \(c,C\), so a coboundary
on either side that has exponent \(t\) satisfies \(t^3=1\): telescope
the three successive twists and apply the result to \(c\) or \(C\).
Thus \(t=1\) in \(U_6\). On the first side, \(A_1\) has order four
and is a Klein group (the group \(P^\vee/Q^\vee\) in type \(D_4\)).
The three-cycle acts nontrivially on it. For an explicit check,
\(d_1\in A_1\) negates \(e_1,e_4\), and \(\delta\) sends this
two-plane to a different plane: with roots
\(\alpha_1=e_1-e_2,\alpha_2=e_2-e_3,\alpha_3=e_3-e_4,\alpha_4=e_3+e_4\),
cycling \(\alpha_1,\alpha_3,\alpha_4\) sends
\(e_1=\alpha_1+\alpha_2+(\alpha_3+\alpha_4)/2\) to a vector with
nonzero \(e_2,e_3\) components. A nontrivial order-three action on
the Klein group fixes only its identity. Hence \(f\mapsto\delta(f)f^{-1}\)
maps \(A_1\) onto \(A_1\), giving all four first-side coboundaries.

On the second side \(B_1=\langle C\rangle\), where \(C\) has order
six. A power \(C^i\) that is a coboundary must have \(3i=0\bmod6\).
On the fixed plane of \(\delta\), \(C\) is the \(G_2\) Coxeter
rotation of angle \(\pm\pi/3\). On its orthogonal complement \(C=-1\):
the full \(D_4\) polynomial is
\((X^3+1)(X+1)\), from the signed cycle type. For \(i=2,4\),
\(C^{-i}\delta\) has no fixed vectors, whereas \(\delta\) fixes a
plane. They cannot be conjugate, ruling out \(C^i=\delta(w)w^{-1}\).
The second side therefore contributes only the identity.
The folded group has Weyl order twelve and \(|K|=48\); equation
\eqref{eq:marginal} gives \(4\cdot12^2/48=12=|\X(G_2)|\).
The geometric injection is onto for the three-cycle. Its image is
fixed by the full \(S_3\) because the same \(G_2\) centralizers and
chamber extensions are fixed by all of \(S_3\). Hence both fixed
sets coincide. Among the 768 inner classes, 12 have stabilizer
\(S_3\), \(96-12=84\) have each of the three named subgroups of
order two, and 504 have trivial stabilizer. There are 180 classes
modulo all automorphisms.

\paragraph{The diagram involution of \(E_6\).}
Number the chain \(0,1,2,3,4\), joining its midpoint \(2\) to \(5\).
Write \(\delta=(0\ 4)(1\ 3)\) and take
\(C=s_0s_4s_1s_3s_2s_5\), a product of the four folded reflections.
Here \(|W|=51\,840\), \(|W^\delta|=1\,152\) and \(|K|=144\).
The certificate below computes the following small intersections:
\[
\begin{array}{c|rrrr}
 t&1&5&7&11\\ \hline
 |A_t\cap\Delta_0|&3&0&0&0\\
 |B_t\cap\Delta_1|&1&0&0&0
\end{array}
\]
Indeed, on a root \(v\) in simple-root coordinates the reflection
\(s_i\) changes just \(v_i\), to \(-v_i+\sum_{j\sim i}v_j\).
Start with the six simple roots and close under these reflections.
On the resulting faithful permutation representation, start the
coboundary list with \(1\) and repeatedly apply
\(d\mapsto s_{\delta i} d s_i\). These are exactly the coboundaries
of the words \(s_iw\) when \(d=\delta(w)w^{-1}\); the process exhausts
their set. The test on the first side reads the heights of the six
roots \(d^{-1}\alpha_i\), since their pairings with \(\rho^\vee\) are
these heights and the simple roots generate the adjoint character
lattice. The second test is equality of permutations \(dC=C^t d\).
This yields \(3\cdot 1\,152^2/144=27\,648=|\X(F_4)|\).
Together with the injection, this completes Theorem~\ref{th:others}.
The other \(18\,634\,752\) inner classes have trivial stabilizer.
For simple types with trivial diagram group every quadruple has
trivial automorphism group by inner rigidity.

\subsection*{Reproducing the \(E_6\) intersections}
The following Python 3 program has no dependencies. It visits
72 roots and 45 coboundaries.
\begingroup\footnotesize
\begin{verbatim}
def closure(seeds, steps):
    queue, seen = list(seeds), set(seeds)
    for v in queue:
        for w in steps(v):
            if w not in seen:
                seen.add(w)
                queue.append(w)
    return queue

adj = [(1,), (0,2), (1,3,5), (2,4), (3,), (2,)]
simple = [tuple(int(i == j) for j in range(6)) for i in range(6)]
def reflect(v, i):
    w = list(v)
    w[i] = sum(v[j] for j in adj[i]) - v[i]
    return tuple(w)

roots = closure(simple, lambda v: (reflect(v,i) for i in range(6)))
index = {v:i for i,v in enumerate(roots)}
one = tuple(range(len(roots)))
s = [tuple(index[reflect(v,i)] for v in roots) for i in range(6)]
def mul(p, q):
    return tuple(p[j] for j in q)

flip = [4,3,2,1,0,5]
def step(d):
    return (mul(s[flip[i]], mul(d,s[i])) for i in range(6))

twists = closure([one], step)
c = one
for i in [0,4,1,3,2,5]:
    c = mul(c,s[i])
powers = [one]
for j in range(12):
    powers.append(mul(powers[-1],c))
assert len(roots) == 72 and len(twists) == 45 and powers[12] == one
for t in [1,5,7,11]:
    a = sum(all(sum(roots[d.index(i)]) % 12 == t for i in range(6))
            for d in twists)
    b = sum(mul(d,c) == mul(powers[t],d) for d in twists)
    print(t,a,b)
\end{verbatim}
\endgroup

\section*{Authorship and source of the counts}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, derived the arbitrary-even type-\(A\) count, the
two separate fork-involution tests and the numerical stabilizer census
in a manuscript of 19--20 November 2026 on quadruple automorphisms. Its
22 November companion also derived the type-\(A\) count,
and its November manuscript \emph{Grothendieck's questions on tori in
apposition, after Kostant and Steinberg}, section \emph{Symplectic folding
and the remaining ambiguity}, identified the generator-fixing stratum
with the symplectic apposition classes. Its 3 December treatment
supplied the Fourier formulas and the local counting argument.
The November folding manuscript credits Claude Opus 5.5 (Anthropic)
at effort high with checks of low-rank counts.
Claude Opus 5.5 (Anthropic) at effort max contributed a reading of
Grothendieck's folder 123 to the 3 December account.

Michel Hua's odd-dimensional proof and his numerical examples are
credited at their points of use.

GPT-6.2 Astra (OpenAI), in Codex, at reasoning effort ultra, produced
the classification of all symplectic pairs by coprime factorizations,
the intrinsic cyclic orders, the alternating-type and multiplier
refinements, the geometric \(D\)- and \(E\)-folding maps, the triality
argument, the separate \(E_6\) multiplier tests, and the present
text and figure. Proofreading, bibliography hygiene, and replay of the
$E_6$ intersection program were carried out by Gemini 4 Neon (Google) at
extra high effort. No human has checked this paper.

To the extent that rights exist in it, they are dedicated to the public domain under the
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}
public domain dedication.

\begingroup\raggedright

\endgroup
\end{document}